\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={One Circle Bi-Lipschitz Conjugate to an Irrational Rotation Makes a Foliated Analytic Exact Twist Map Analytically Integrable Nearby},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\RR}{\mathbb R}
\newcommand{\TT}{\mathbb T}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\id}{\mathrm{id}}

\title[Analytic integrability from one bi-Lipschitz conjugacy]{One Circle Bi-Lipschitz Conjugate to an Irrational Rotation Makes a Foliated Analytic Exact Twist Map Analytically Integrable Nearby}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25770070}{December 29, 2026, 22:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DXPWG.TPNSG}{mathpreprints.org/DXPWG.TPNSG}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let a real analytic exact symplectic positive twist map preserve each graph
of a continuous foliation of an open band. We prove that an irrational
leaf has a neighborhood with analytic action-angle coordinates if and
only if its base dynamics is bi-Lipschitz conjugate to a rotation.
There is no arithmetic restriction on the rotation number.
In particular, if the foliation has a locally bi-Lipschitz
parametrization by graphs, it admits analytic action-angle
coordinates throughout the band.
Outside a set of rotation numbers of Hausdorff dimension at most
one half, a bi-Lipschitz conjugacy on a single continuous
invariant graph implies that the graph and
the conjugacy are analytic, even without a surrounding foliation.
The proof first obtains square-integrable curvature on a single graph
by comparing opposite secants. In a filled band an iteration at the scale of a
convergent denominator then uses the nearby periodic graphs to
remove the small divisors.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/DXPWG.TPNSG}{mathpreprints.org/DXPWG.TPNSG} and \href{https://github.com/david44hello/paper_twist_band_integrability/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 22:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25770070}{doi:10.5281/zenodo.25770070} (latest \href{https://doi.org/10.5281/zenodo.25770069}{25770069}) \textperiodcentered{} \href{https://github.com/david44hello/paper_twist_band_integrability/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_twist_band_integrability/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
Exact area-preserving twist maps of the cylinder are the discrete-time
models of Hamiltonian systems with two degrees of freedom. For a real
analytic strictly convex table of positive curvature the billiard map, away from
grazing, is an example. Near an invariant circle such a map is as
simple as possible when it has analytic action-angle coordinates.
Every nearby orbit then lies on an invariant circle, and the map turns that
circle by a fixed angle.

Take a real analytic exact positive twist map, and suppose we only know that a band
is filled by invariant graphs that depend continuously on a parameter. Do such coordinates exist? Near a rational circle
they do, by a theorem of Chen \cite{Joint}. Near an irrational circle small
divisors appear. We show that it is enough to know one thing
about that one circle, namely that its dynamics is conjugate to a
rotation by a bi-Lipschitz map (Theorem~\ref{thm:main}). If the foliation itself has a locally
bi-Lipschitz parametrization, the coordinates exist on the whole band (Corollary~\ref{cor:band}). The rotation number may
be any irrational number, and no further regularity of the neighboring circles is
assumed. We also treat a single invariant graph
without a surrounding foliation. There a bi-Lipschitz
conjugacy is automatically analytic, outside a set of rotation numbers of
Hausdorff dimension at most one half (Theorem~\ref{thm:single}).

This paper builds on the work of Arnaud \cite{Arnaud}, Arnaud and
Zavidovique \cite{AZ}, Chen \cite{Analytic,Joint} and OpenAI
\cite{Phase,Collar}, as described after each statement and in the proofs. The new
ingredients are an energy estimate that gives a square-integrable second
derivative of a single invariant graph, an iteration at the scale of a convergent
denominator that starts from an irrational circle, and the arithmetic
result for a single graph.

\subsection*{Setting and results}
Use $\TT=\RR/(2\pi\ZZ)$ and canonical coordinates $(x,p)$ on the cylinder.
Let $F$ be a real analytic exact symplectic twist diffeomorphism
on a neighborhood of an open band foliated continuously by invariant
graphs over $\TT$. We take the positive sign $\partial_p F_1>0$,
use a lift isotopic to the identity and write the local generating
function in the convention
\[
 (x,p)\mapsto(X,P),\qquad p=L_1(x,X),\quad P=-L_2(x,X),\quad L_{12}>0 .
\]
Here $F=(F_1,F_2)$, and subscripts of $L$ denote partial derivatives.
Thus $L$ is periodic under simultaneous translation by $2\pi$.
We work near compact subbands, where the twist makes $(x,X)$
coordinates and exactness supplies this single-valued generating
function. A graph is always a continuous graph over $\TT$.
The base dynamics of an invariant graph, also called its base successor, is the
increasing homeomorphism that $F$ induces on the base coordinate
$x\in\TT$. Its step is the rotation number of the chosen lift, measured in
radians per iterate.
A step $\alpha\in\RR$ is irrational when $\alpha/(2\pi)\notin\mathbb Q$.
A filled band means that every graph of the foliation is individually
invariant. We call these graphs the leaves, and we identify a leaf with the
function $\gamma$ whose graph $p=\gamma(x)$ it is.

\begin{theorem}\label{thm:main}
Let the base dynamics of one leaf with irrational step
$\alpha$ be conjugate to $y\mapsto y+\alpha$ by an increasing
bi-Lipschitz circle homeomorphism. Then on an open subband about
that leaf there are real analytic coordinates $(y,t)$ in which
the leaves are $t=\mathrm{constant}$ and the map is
$(y,t)\mapsto(y+t,t)$. The base projection is an increasing
analytic diffeomorphism on each such circle.
In canonical analytic coordinates $(y,I)$ the same map is
$(y,I)\mapsto(y+\omega(I),I)$ with $\omega'(I)>0$ and
$t=\omega(I)$.
Conversely, if such coordinates exist near a leaf, then its base dynamics is
bi-Lipschitz conjugate to a rotation.
\end{theorem}

We call coordinates $(y,I)$ as in the theorem analytic action-angle coordinates.

Once we have the coordinates $(y,t)$, in which the area form is
$J(t)\,\dd y\wedge\dd t$ with $J>0$ (Section~\ref{sec:finish}, where
$J=\det D\Phi$), the choice $\dd I=J(t)\,\dd t$ gives the canonical coordinates.
The converse follows by restricting the coordinates.
Even if one merely has a regular analytic parametrization of the foliation
conjugating the map, the base derivative cannot vanish on a leaf.
A vertical tangent would map to a nonvertical one by twist, and
the graph property makes the base derivatives nonnegative.
More explicitly, a regular vertical tangent vector would have
images with opposite horizontal signs under $DF$ and $DF^{-1}$,
which is impossible for the consistently oriented parametrizations.

Chen \cite{Joint} obtains such coordinates $(y,t)$ near every leaf with rational step.
The arithmetic issue at an irrational step concerns the width of
such charts as the periods tend to infinity. Neither a bound on the
derivatives of the given conjugacy beyond bi-Lipschitz regularity
nor uniform data on nearby irrational leaves are assumed here.

\begin{corollary}\label{cor:band}
Suppose the foliation admits a parametrization
$(x,c)\mapsto(x,\gamma_c(x))$ that is locally bi-Lipschitz.
Then the whole band admits analytic action-angle coordinates.
For this conclusion on an open subband about a given leaf $\gamma$
it suffices that a sequence of distinct leaves $\gamma_j$ converge
uniformly to it with a fixed finite constant $C$ satisfying
\[
 \sup_x|\gamma_j(x)-\gamma(x)|
 \le C\inf_x|\gamma_j(x)-\gamma(x)|.
\]
\end{corollary}
\begin{proof}
For the local assertion normalize area on each region between the
graphs of $\gamma_j$ and $\gamma$ to a probability, as in
\cite[equation (7) and Lemma 2.1]{AZ}. These measures are invariant and the
densities of their base projections relative to normalized length
are between $1/C$ and $C$. A weak limit is supported on the chosen
leaf and has the same bounds for its base projection. Integrating
this density gives a bi-Lipschitz change of base coordinate making
the dynamics an increasing length-preserving homeomorphism, hence
a rotation. Use Theorem~\ref{thm:main} or, at rational steps,
\cite{Joint}.

The first hypothesis gives this comparison on every compact subband.
Normalize each local chart by choosing $y=0$ above $x=0$.
The phase adjustment is analytic by the inverse function theorem.
These normalized charts agree on overlaps because an increasing
conjugacy on an irrational circle is unique up to translation, and
irrational leaves are dense by the order argument below. This gives
a global chart. Its area coefficient depends only on $t$ by invariance
and density. Integrating that coefficient in $t$ gives an action variable.
\end{proof}

Arnaud and Zavidovique \cite[Corollary 1.5 and \S6.3]{AZ} obtain
continuous action-angle coordinates, a $C^1$ lamination and
leafwise $C^1$ conjugacies under Lipschitz integrability for
symplectic twist maps. The area argument above gives the bi-Lipschitz
conjugacy on each leaf directly. The analytic conclusion uses both exact
invariance of the filled band and analyticity of the map.
For billiards with an analytic strictly convex boundary of positive
curvature, one can use the ordinary length generating function in
scaled arclength coordinates away from grazing. The conclusion here
is local to the band and makes no assertion of its extension to grazing.

\begin{theorem}\label{thm:single}
Let $\alpha\in\RR$ admit constants $c>0$, $2\le\tau<\infty$
and arbitrarily large positive integers $Q$ for which
\[
 \operatorname{dist}(n\alpha,2\pi\ZZ)
        \ge \frac{c}{Q(1+n/Q)^\tau}\qquad(n\in\ZZ,\ n\ge1).
\]
Such a step is irrational, and the set of steps that admit no such
constants has Hausdorff dimension at most $1/2$. Let a real analytic
exact symplectic positive twist map, defined on a neighborhood of a
continuous graph over $\TT$, leave this graph invariant, and let its base
dynamics be conjugate to $y\mapsto y+\alpha$ by an increasing
bi-Lipschitz circle homeomorphism. Then the graph and the conjugacy
are real analytic. No neighboring invariant graphs are required.
\end{theorem}

For a single invariant graph Arnaud \cite[Corollary 4]{Arnaud}
already proves $C^1$ regularity of the graph and of the conjugacy
under the bi-Lipschitz assumption, even for a $C^1$ twist map.
We give a direct proof with a square-integrable second derivative
of the graph in our setting and use that extra estimate in
both theorems.

\subsection*{Idea of the proof}
Let $V$ be a lift that conjugates the rotation by the step $t$ to the
base dynamics of an invariant graph. Such lifts satisfy a second-order
difference equation $E_t(V)=0$, the discrete Euler--Lagrange equation of the
generating function. At a regular solution with positive derivative, its linearization in a variation $V'w$ takes a difference
of $w$, multiplies it by a positive coefficient and takes another difference. To invert a
difference we divide the $n$th Fourier coefficient by a number of
modulus $|e^{\ii nt}-1|$, and without an arithmetic condition on $t$
these divisors can be arbitrarily small. The proof has four steps.

\emph{Regularity} (Section~\ref{sec:geometry}). We compare the secants of the graph
over the increments $h$ and $-h$. Since the map twists, the deviation of each secant from
the tangent, suitably normalized, satisfies an equation that contains its square with a
coefficient whose sign is opposite to that of $h$. We integrate both equations over the circle and
subtract them. The leading term is the same in both and cancels, and the two squares add up. This bounds
the second derivative of the graph in $L^2$.

\emph{Smoothing} (Section~\ref{sec:smoothing}). Let $Q$ be the denominator of a
convergent of $\alpha/(2\pi)$. We smooth the given conjugacy at the scale $s=1/Q$. The
error in the equation is then a difference of a function $A$ plus a remainder $R$, where
$A=o(s^2)$ in $L^2$ and $R=o(s^3)$ in $L^1$. The function $A$
requires one inversion of a difference and $R$ requires two.

\emph{Resonances} (Section~\ref{sec:scaled}). For complex steps within a distance
of order $s^2$ from $\alpha$, the divisors of a few modes vanish at nearby rational steps. With a frequency
cutoff $KQ$, where $K\ge2$ is an integer, there are only $O(K^2)$ such modes. At those rational steps the periodic graphs of the
filled band show that the coefficients to be divided also vanish, up to
quadratically small errors. For the second division we use the same information
for the first derivative in the step. After the resonant values are
subtracted, each inversion costs one factor $Q$, up to polynomial losses in $K$ and in the inverse
of the scaled loss of width. The corrections of $V$ are therefore small compared with $s$, and a
Newton iteration makes the error smaller than any prescribed power of $s$.

\emph{Convergence} (Section~\ref{sec:finish}). This is a sufficiently good start for an analytic
iteration, although the widths of its domains tend to zero with $s$. The limit is an
analytic family of invariant circles. Area preservation shows that it is a chart, and
the uniqueness of the periodic graphs, together with continuity, identifies its circles with the given ones.

For a single graph (Section~\ref{sec:single}) no periodic graphs are assumed nearby.
The step stays fixed, and the arithmetic condition of Theorem~\ref{thm:single} bounds the cost of
both inversions directly. The dimension of the exceptional set follows from continued fractions.

\subsection{The periodic data}
We recall the order argument of \cite[\S1]{Analytic} and
\cite[``Setup'']{Joint}. The lifted successors on the base are increasing
circle homeomorphisms and strictly ordered by twist. Rotation varies
continuously and monotonically. Strictly ordered lifts $f<g$ cannot
have the same irrational rotation. Indeed, take a nondecreasing
degree-one semiconjugacy $h$ from $g$ to translation by the common step.
Then $h(g(x))-h(f(x))\ge0$ has integral zero against an invariant
probability of $f$, by the translation number formula. On its support
the intervals $[f(x),g(x)]$ would therefore lie in plateaux of $h$.
Only finitely many such plateaux have the required positive minimum
length, whereas the projected orbit in the support would have
infinitely many distinct images.

If the rotation were constant and rational on an interval of leaves,
there would be an open subband on which the
corresponding iterate fixes almost every point by area recurrence
on compact subbands. Indeed on each circle only periodic points
can recur for that iterate. The iterate would be the identity
throughout this subband, contradicting strict order of the lifted
iterates. Hence rotation varies strictly. At step $2\pi l/q$,
approach the graph from both sides. The lifted $q$th base iterate
minus $x+2\pi l$ has opposite strict signs on the two sides, so
vanishes identically on the graph. In particular a trajectory in
the band with this lifted base return lies on that unique graph and
returns in momentum as well.

\subsection{Notation and starting point}
Let $V_0$ denote the lift of the given conjugacy, from the rotation to the base, $\gamma$
the momentum graph and $f$ its base successor. Write $T_t$ for
translation of the argument $y$ by $t$, $\Delta_t=T_t-1$,
$\nabla_t=1-T_{-t}$. A prime means differentiation in $y$.
For a trial degree-one lift $V=V(y,t)$ set
\[
 \begin{split}
 E=E_t(V)&=V'\{L_1(V,T_tV)+L_2(T_{-t}V,V)\},\\
 a=a_t(V)&=V'(T_t V')L_{12}(V,T_tV).
 \end{split}
\]
The phase mean $\av{E}$ vanishes by differentiating the mean action
under translation, first on the real domain and then by the identity theorem.
For periodic functions $\|\cdot\|_p$ denotes the supremum of normalized
horizontal $L^p$ norms on the stated strip over all stated parameters.
A row is a horizontal line $\Im y=\mathrm{const}$ in the strip.

Our starting point is the two-division construction of
OpenAI \cite[Proposition 3.3 and Lemmas 3.4--3.5]{Collar},
\cite[\S4]{Phase}, in the interior form of Chen \cite{Joint}.
In particular the use of nearby periodic graphs to construct
compatible first jets is theirs. The difficulty is to start with a
roughly parametrized irrational leaf. First we prove a regularity
estimate for a single graph, without a filled band. We then smooth
and keep the equation in the form $E=\nabla_t A+R$. On the scale
$s=1/Q$ of a convergent denominator we need only
$\|A\|_2=o(s^2)$ and $\|R\|_1=o(s^3)$. The two terms have different
numbers of divisions left to perform. We retain this distinction
through the nonlinear changes of phase and the rational jet
construction, until the errors meet the polynomial smallness
requirement for the final analytic iteration.
\section{Regularity of one graph}\label{sec:geometry}

We first use only the invariant graph at step $\alpha$. Write
$\gamma$ for its momentum as a function of the base coordinate and
$f$ for the successor on the base, so that
\[
    f(V_0(y))=V_0(y+\alpha),\qquad
    P(y)=(V_0(y),\gamma(V_0(y))),\qquad F(P(y))=P(y+\alpha).
\]
We use lifts throughout. Sobolev regularity of a degree-one lift
refers to its periodic displacement.

\begin{lemma}\label{lem:graph}
If $V_0$ is increasing and bi-Lipschitz and $\alpha/(2\pi)$ is
irrational, then $\gamma,f\in W^{2,2}(\TT)$ and $V_0$ is $C^1$
with everywhere positive derivative.
\end{lemma}

\begin{proof}
Put $T=T_\alpha$ and $\Delta=T-1$. The identity
$\gamma(V_0)=L_1(V_0,TV_0)$ gives a Lipschitz graph.
At almost every $y$, derivatives of $P$ exist at all
$y+j\alpha$, $j\in\ZZ$. Write $k=V_0'$ at these points and fix
$0<m\le k\le M$. Use the frame
\[
                   e=P',\qquad n=(0,1/k).
\]
The frame has determinant one and is uniformly bounded with
bounded inverse. Since $DF(P)e=Te$ and $F$ preserves area,
the matrix from this frame to the next is
\[
       \begin{pmatrix}1&b\\0&1\end{pmatrix},
       \qquad b=\frac{\partial_p F_1(P)}{k\,Tk}.
\]
Positive twist gives a uniform positive lower bound for $b$.

\paragraph{Secants with opposite increments.}
For either sign of small $h\ne0$ write
\[
             P(y+h)-P(y)=u_h e(y)+v_h n(y).
\]
Suppress the subscript $h$ temporarily. We have $|u|\asymp |h|$
with $u$ of the same sign as $h$, and $v=O(|h|)$. By Taylor
expansion,
\[
             \Delta v=O(h^2),\qquad \Delta u=bv+O(h^2).
\]
For $N=\lceil |h|^{-1/2}\rceil$ sum the second identity along
the first $N$ iterates. Using $T^jv=v+O(jh^2)$ in this sum gives
$|v|\le C(|h|/N+Nh^2)=O(|h|^{3/2})$.

Set $D_h=v/u^2$. Let $(d,c)$ be the coordinates of
$D^2F(P)[e,e]/2$ in the next frame. The quadratic expansion gives
\begin{align*}
  \Delta v &=c u^2+O(|h|^3(1+|D_h|)),\\
  \Delta u &=u^2(b D_h+d)+O(|h|^3(1+|D_h|)).
\end{align*}
Indeed the terms omitted cost $O(|uv|+v^2+|h|^3)$.
Expanding $(v+\Delta v)/(u+\Delta u)^2$ now gives
\begin{equation}\label{eq:secants}
   \Delta D_h=c-2b u_h D_h^2
         +O(|h|(1+|D_h|))+O(|h|^{3/2}D_h^2).
\end{equation}
Here $|\Delta u/u|\le C|h|(1+|D_h|)=O(|h|^{1/2})$ and
$h^2|D_h|^3=O(|h|^{3/2}D_h^2)$. All bounds hold uniformly on
the full measure set of frames above.

Integrate \eqref{eq:secants} in $y$ for $h>0$ and subtract the
integrated identity for $-h$. The left sides vanish by translation
and the two $c$ terms cancel. The two squares occur with the
same sign since $u_h>0>u_{-h}$. Their coefficients in absolute
value are bounded below by a positive multiple of $h$.
Absorbing the last errors and using Young's inequality on the
linear terms gives
\begin{equation}\label{eq:curvaturebound}
                   \int_{\TT}(D_h^2+D_{-h}^2)\,dy\le C .
\end{equation}

\paragraph{Changing the horizontal increment.}
Put $x=V_0(y)$ and $\ell=V_0(y+h)-V_0(y)$. Then
\[
     D_h=k^3\,\frac{\gamma(x+\ell)-\gamma(x)-\ell\gamma'(x)}
                         {\ell^2}.
\]
Integrate \eqref{eq:curvaturebound} over $r/(2M)<h<3r/m$.
For every $y$ the range of $\ell$ contains $[r,2r]$. Both
changes of variables, first from $h$ to $\ell$ and then from
$y$ to $x$, have bounded Jacobians and inverses. It follows that
\[
 \frac1r\int_r^{2r}\int_{\TT}
 \left|\frac{\gamma(x+\ell)-\gamma(x)-\ell\gamma'(x)}{\ell^2}
 \right|^2 dx\,d\ell\le C .
\]
Select increments $\ell\downarrow0$ with bounded $L^2$ norms
of these quotients. Their distributional limit is $\gamma''/2$
by moving the translation and derivative onto a smooth test
function. Weak compactness gives $\gamma\in W^{2,2}$ and hence
$f(x)=F_1(x,\gamma(x))$ also belongs to $W^{2,2}$.

\paragraph{Continuous speed.}
The derivative $f'$ is now continuous, and it is strictly positive
since $f$ is bi-Lipschitz. Put $\phi=(\log f')\circ V_0$.
We have $\phi=T\log k-\log k$ almost everywhere. Define $S_j$
for $j\in\ZZ$ by $S_0=0$ and $S_{j+1}-S_j=T^j\phi$.
These continuous functions are uniformly bounded almost everywhere
by the identity for $\phi$, hence everywhere.
The bounded lower semicontinuous function $B=\sup_{j\in\ZZ} S_j$
satisfies $TB=B-\phi$. Its pointwise oscillation is upper
semicontinuous and invariant under the irrational rotation. It
vanishes at some point by the Baire theorem, so minimality makes
it zero everywhere. Thus $B$ is continuous. By ergodicity
$\log k+B$ is constant almost everywhere. Integrating the positive
continuous representative of $k$ proves the assertion about $V_0$.
\end{proof}

\section{Smoothing the conjugacy}\label{sec:smoothing}

\begin{lemma}\label{lem:smooth}
For all sufficiently small $s>0$ there is a real analytic lift $V$
with $V-y$ a trigonometric polynomial of degree at most $1/s$.
On $|\Im y|\le s$ it satisfies, uniformly,
\[
       V(y)=V_0(\Re y)+O(s),\qquad V'(y)=k(\Re y)+o(1).
\]
At $t=\alpha$ there are real-symmetric holomorphic periodic
functions $A,R$ on this strip, with zero means, such that
\begin{equation}\label{eq:smoothed}
 E_\alpha(V)=\nabla_\alpha A+R,\qquad
               \|A\|_2=o(s^2),\qquad \|R\|_1=o(s^3).
\end{equation}
The real parts of $V'$, $a_\alpha(V)$ and their reciprocals are
bounded below by a positive constant and their moduli are
uniformly bounded.
\end{lemma}

\begin{proof}
Take a real even Schwartz kernel $K$ whose Fourier transform
$\int K(a)e^{-\ii a\xi}\,da$ is smooth, supported in $[-1,1]$
and equal to one near zero. Thus $\int K=1$ and all moments of
positive integer order vanish. Set
\[
                   V(y)=\int_{\RR} K(a)V_0(y+sa)\,da .
\]
The convolution preserves the affine part and has the indicated
frequency cutoff. For real $y,v$, evaluation at $y+\ii v$ uses
the kernel $K(a-\ii v/s)$ against the same real input. These
kernels decay faster than any power uniformly for $|v|\le s$,
by Fourier inversion and integration by parts. Since $k$ is
continuous by Lemma~\ref{lem:graph}, this gives both uniform
estimates. The last assertion follows by positive twist and
compactness.

\paragraph{The real successor error.}
Write $T=T_\alpha$ and $\delta=TV-f(V)$ on the real axis. We claim
\begin{equation}\label{eq:successorerror}
        \|\delta\|_{L^2(\TT)}=o(s^2),\qquad
        \|\delta'\|_{L^2(\TT)}=O(s).
\end{equation}
Indeed, $TV$ is the convolution of $f(V_0)$ with the same kernel.
Let $W=V_0(y+sa)-V(y)$. Then $|W|\le Cs(1+|a|)$ and
$\int K(a)W\,da=0$. Each map $V+\tau W$, $0\le\tau\le1$,
has derivative bounded above and below by positive constants
uniformly in $a,s,\tau$. Composition with any of these maps is
therefore bounded on periodic $L^2$ with a common bound.
Expand $f(V+W)$ to first order with integral remainder. The
linear term integrates to zero, so Minkowski's inequality gives
a bound $Cs^2\|f''\|_{L^2(\TT)}$ for the error. For smooth $f$
the error is $o(s^2)$ since $W/s\to a k(y)$ uniformly in $y$ for
fixed $a$, and $\int a^2K(a)\,da=0$. Approximating the periodic
part of $f$ in $W^{2,2}$ proves the first estimate. Differentiation
gives
\[
   \delta'=\int_{\RR} K(a) k(y+sa)
                   \big(f'(V+W)-f'(V)\big)\,da .
\]
Integrating $f''$ along the same segments gives the second bound
in \eqref{eq:successorerror}.

\paragraph{Separation of the errors.}
On the real axis put
\[
 A_0=V'L_{12}(V,f(V))\delta,\qquad
 R_0=E_\alpha(V)-\nabla_\alpha A_0 .
\]
On the edge from $V$ to $TV$ we have
\[
 V'\big(L_1(V,TV)-\gamma(V)\big)= A_0+O(\delta^2).
\]
The identity $L_2(x,f(x))=-\gamma(f(x))$ gives
$L_{12}(x,f(x))+(L_{22}(x,f(x))+\gamma'(f(x)))f'(x)=0$.
Using $TV'=f'(V)V'+\delta'$ we obtain
\begin{align*}
 (TV')\big(L_2(V,TV)+\gamma(TV)\big)
    &=-A_0+O(|\delta\,\delta'|+\delta^2)\\
    &\quad +(TV')\big(\gamma(TV)-\gamma(f(V))
                              -\gamma'(f(V))\delta\big).
\end{align*}
Since $\gamma''\in L^2$, Cauchy--Schwarz gives a $1/2$-H\"older
bound on $\gamma'$. Thus the last line costs
$O(\|\delta\|_{L^2(\TT)}^{3/2})=o(s^3)$ in $L^1$. The other
remainders cost $o(s^3)$ by \eqref{eq:successorerror}. Shifting
the second identity back one edge and adding cancels the momenta.
Hence $\|A_0\|_{L^2(\TT)}=o(s^2)$ and
$\|R_0\|_{L^1(\TT)}=o(s^3)$.

\paragraph{Analytic rows.}
Let $\Pi_s$ be a Fourier multiplier with symbol $\chi(sn)$ at
frequency $n$, for a real even smooth function $\chi$ equal to
one on $[-12,12]$ and zero outside $[-24,24]$. This maps real-axis
$L^p$ boundedly into horizontal $L^p$ for $|\Im y|\le s$,
$1\le p\le\infty$. Indeed the kernel is a periodization of the
scaled inverse transform, with uniformly bounded absolute integral
on those rows. Set
\[
 A=\Pi_s A_0-\av{A_0},\qquad
 R=\Pi_s R_0+(1-\Pi_s)E_\alpha(V).
\]
The Euler mean is zero by translating both ends in the mean
action. Thus both means vanish and the identity in
\eqref{eq:smoothed} follows by commutation with translations.

To bound the last tail put $V_b$ equal to the same smoothing at
scale $\sqrt{s}$. The difference $V-V_b$ is a trigonometric
polynomial of degree at most $1/s$ and is $O(\sqrt{s})$ on the
$s$ strip. Expand each partial of $L$ in the Euler expression
at the pair from $V_b$ through degree seven in these differences,
keeping the factor $V'$ unchanged. The remainder on the $s$ strip
is $O(s^4)$ even after applying $1-\Pi_s$, using the real-axis
kernel along each horizontal row. Each Taylor coefficient is
periodic, holomorphic and uniformly bounded on the $\sqrt{s}$
strip by the fixed analytic neighborhood of the original graph.
Truncating its Fourier series at $1/s$ costs
$O(s^{-1/2}\exp(-c/\sqrt{s}))$ on the $s$ strip. The products
that remain, including $V'$, have degree at most $9/s$ and are
killed by $1-\Pi_s$. This proves the required estimates.
\end{proof}
\section{Iteration at a convergent denominator}\label{sec:scaled}

We prove the following starting estimate for the final iteration.
Throughout, the parameter and phase neighborhoods are complex.
All lifts are real on the real domain.

\begin{proposition}\label{prop:scaled}
Fix any positive integer $m$. For arbitrarily large convergent
denominators $Q$ of $\alpha/(2\pi)$, put $s=1/Q$. There is a
holomorphic lift $V$ on
\[
            |\Im y|<c s,\qquad |t-\alpha|<c s^2
\]
such that $\|E_t(V)\|_\infty\le s^m$ on the same domain, taking
a smaller common constant $c$ if needed for the shifts.
Here $c>0$ is independent of $Q$. The displacement $V-y$ is bounded,
and $V',a$ and their reciprocals have bounded modulus and uniformly
positive real part. The real states lie in a fixed compact subband,
and the pairs of arguments are in a fixed analytic neighborhood of
the original real pairs, with a uniform margin.
\end{proposition}

\subsection{Starting the parameter disk}

Start with the lift of Lemma~\ref{lem:smooth} at $\alpha$.
Write $a_0(y)=L_{12}(V_0(y),V_0(y+\alpha))k(y)k(y+\alpha)$
with $k=V_0'$. This is continuous and positive. Choose real
trigonometric polynomials $Z$ with
\[
         1+\Delta_\alpha Z\longrightarrow
         \frac{1}{a_0\av{1/a_0}}
\]
uniformly on the circle. Approximate the right side minus one by
mean-zero trigonometric polynomials and invert the nonzero
multipliers individually. Let the index increase so slowly with $Q$
that the same convergence holds to the real trace at $\Re y$ on
each strip of width $O(s)$ and $\|Z\|_\infty+\|Z'\|_\infty=o(1/s)$
there. This is possible by taking each fixed polynomial first.

Set $e=t-\alpha$, $g(y)=y+e Z(y)$, $|e|<s^2/10$, and replace $V$ by
$V\circ g$. We verify on a smaller strip of width a fixed positive
multiple of $s$ that
\begin{equation}\label{eq:startpair}
 E_t(V\circ g)=\nabla_t A_1+R_1,\qquad
                 \|A_1\|_2=o(s^2),\qquad \|R_1\|_1=o(s^3).
\end{equation}
In the following calculation $V$ without composition still denotes
the initial lift. Its first derivative tends uniformly to the
continuous real trace, so $V''=o(1/s)$ on smaller strips by Cauchy
after subtracting a local constant. The same derivative estimate
holds for $a_\alpha(V)$. The forward neighbor is displaced from
$g(y)+\alpha$ by
\[
 B(y)=e(1+\Delta_t Z(y))
      =e(1+\Delta_\alpha Z(y))+o(s^2),
 \qquad \|B\|_\infty=O(s^2),\quad \|B'\|_\infty=o(s).
\]
The backward displacement is $-T_{-t}B$. Expand the two partials
at the old neighbors. The quadratic errors are $o(s^3)$ since the
second derivatives in the neighboring phases are $o(1/s)$.
Writing $A,R$ for the initial errors and $a=a_\alpha(V)$ gives
\[
 E_t(V\circ g)=g'\big\{ \nabla_t(A\circ g+(a\circ g)B)
                       +R\circ g\big\}+o_{L^1}(s^3).
\]
Indeed changing $g(y)-\alpha$ to $g(y-t)$ costs
$O(s^2)\|A'\|_2=o(s^3)$ for $A$ and $o(s^3)$ for $a$ multiplied by $B$.
The composition estimates used here follow also from the local
submean bounds in Section~\ref{sec:norms}. Moving $g'$ inside the difference costs $o(s^3)$ in
$L^1$ since $\nabla_t g'=T_{-t} B'$. Finally
$g'(a\circ g)B=e/\av{1/a_0}+o(s^2)$ uniformly.
Subtract this constant in phase from the flux. This proves
\eqref{eq:startpair}, including the uniform margins of the proposition.

\subsection{Norms and losses for one step}\label{sec:norms}

Use rectangular domains $|\Im y|<r s,\ |t-\alpha|<d s^2$, with
$r,d$ bounded above and below by fixed positive constants and
$d\le1/10$. Assume the stated margins and
\begin{equation}\label{eq:pair}
 E=\nabla_t A+R,\qquad \|A\|_2\le s^2\epsilon,\quad
 \|R\|_1\le s^3\epsilon,\qquad 0<\epsilon<1 .
\end{equation}
All the functions are holomorphic and $\av{R}=0$.
Fix a loss $\eta$ in each of $r$ and $d$, smaller than a tenth
of their lower bounds. Let $K\ge 2$ be an integer and $N=KQ$.
In the step $O_*(b)$ denotes a bound $C(K+\eta^{-1})^B b$
for fixed $C$ and $B$, allowed to change finitely many times.
We assume
\[
    K\eta\ge C_0\log(1/\epsilon),\qquad
    C_0(K+\eta^{-1})^{B_0}\epsilon\le 1,\qquad
    s(K+\eta^{-1})^{B_0}\le 1/C_0
\]
for sufficiently large fixed constants.
Each of the finitely many successive restrictions in one step may
use a small fixed fraction of the total loss. We describe the
nesting in the division argument below. A shift by $t$ consumes at
most $s^2/10$ of phase width. A $y$ derivative costs $O_*(1/s)$ and
a $t$ derivative $O_*(1/s^2)$ in any of our norms by Cauchy.
In particular, there is no loss of a power of $Q$ in a scaled
parameter derivative $s^2\partial_t$.

Here are two local bounds used repeatedly. For $p=1,2$ and
$h$ a fixed small fraction of $\eta s$, the submean inequality gives
\[
 |B(z)|^p\le C h^{-2}\int_{|w-z|<h}|B(w)|^p\,\dd\mathrm{area}(w).
\]
Taking the supremum over displacements at most $h/2$ on the left
and doubling the radius on the right shows, by integration along
a horizontal row, that such compositions preserve the $L^p$ bound
up to a constant. The supremum bound costs $O_*(s^{-1/p})$.
For $c_1Q\le q\le 2KQ$ and a primitive step $t_0=2\pi l/q$,
\begin{equation}\label{eq:sample}
 \left(q^{-1}\sum_{j=0}^{q-1}
 \sup_{|v|\le h/2}|B(y+jt_0+v)|^p\right)^{1/p}
                  \le O_*(\|B\|_p)
\end{equation}
on a smaller strip. Indeed the enlarged disks have overlap at
most $C(1+qh)$, and $qh$ is bounded below by a constant times
$\eta$. The same statements for suprema require no integration.

\subsection{The effect of a phase change}

Write $g=\id+w$, $D=\Delta_t w$ and assume
\begin{equation}\label{eq:ws}
       \|w\|_\infty=O_*(s\epsilon),\qquad
       \|D\|_2=O_*(s^2\epsilon).
\end{equation}
We have
\begin{equation}\label{eq:quad}
 E_t(V\circ g)=\nabla_t(A+aD+X)+R+Y,\qquad
 \|X\|_2=O_*(s^2\epsilon^2),\quad
 \|Y\|_1=O_*(s^3\epsilon^2).
\end{equation}
This is a finite change version of the weighted linearization in
\cite[``Setup'', (1)]{Joint}. To verify it, put a minus subscript for
$T_{-t}$. The arguments on the two sides of $g(y)$ are displaced
in phase by $D,-D_-$. Taylor expansion gives
\[
 E_t(V\circ g)=g'\{E\circ g+(a\circ g)D
       -a(g(y)-t)D_-+O_*(s^{-1}(|D|^2+|D_-|^2))\}.
\]
Here we used the bound on $V''$ and all displacements are smaller
than the available margins. Replacing $g(y)-t$ by $g(y-t)$
in $a$ and in the backward term of $\nabla_t A$ costs
$O_*(s^3\epsilon^2)$ in $L^1$, by Cauchy--Schwarz applied to
$D_-$ with $A'$ and to $D_-^2$ with the uniform bound on $a'$.
With $J=A\circ g+(a\circ g)D$ we obtain
\[
 E_t(V\circ g)=\nabla_t(g'J)+g'(R\circ g)
      -(g'-g'_-)\,J_- +O_{*,L^1}(s^3\epsilon^2).
\]
Use $g'-g'_-=D'_-$, $\|D'\|_2=O_*(s\epsilon)$ and
$\|J\|_2=O_*(s^2\epsilon)$. Taking $X=g'J-A-aD$ and using
$\|g'-1\|_\infty=O_*(\epsilon)$ and Cauchy for the changes of
argument proves \eqref{eq:quad}. All bounds hold also for
$s^2\partial_t X,s^2\partial_t Y$ on slightly smaller disks
when \eqref{eq:ws} holds there with a margin.

\subsection{Rational compatibility at the scaled norms}

Take any reduced $t_0=2\pi l/q$ in the parameter disk with a
margin $\eta s^2/10$, $q\le 2N$. Then $q\ge Q/4$. In fact for
$0<|n|\le Q/4$ the comparison with a convergent $2\pi p/Q$
gives distance of $n\alpha$ from $2\pi\ZZ$ at least
$(3/4)2\pi/Q$, and a change by at most $s^2/10$ in step
cannot cancel it. We construct a local phase change $w$ satisfying
\eqref{eq:ws} such that $E_t(V\circ(\id+w))$ vanishes to first
order, including the value and the derivative, at $t_0$.
This is the compatibility argument of \cite[``One step'']{Joint}
with a different Dirichlet estimate and nonlinear control.

\paragraph{Fixed endpoints.}
At $t_0$ evaluate the coefficients along $y+jt_0$. For vectors
write $D_j=w_{j+1}-w_j$ with $w_0=w_q=0$, and
$\nabla B_j=B_j-B_{j-1}$ at interior indices. Use normalized
discrete norms with divisor $q$. The system
\[
                  \nabla(aD)+\nabla B+C=0
\]
has a unique solution with
\begin{equation}\label{eq:dir}
 \|D\|_2\le C_2(\|B\|_2+q\|C\|_1),\qquad
 \|w\|_\infty\le q\|D\|_2 .
\end{equation}
Indeed integrate once and choose the constant for zero sum of $D$,
using $\Re\sum 1/a_j\ge c_2 q$. The same estimates hold on
cycles for $C$ of zero sum and $w$ of zero mean. In the cycle case
the bound on $w$ follows by subtracting its mean.

For the actual stationary equations take the nodes
$V(y+jt_0+w_j,t_0)$ and multiply each interior Euler equation
by $V'(y+jt_0+w_j,t_0)$. In the ball
\[
        \max\{s^{-1}\|w\|_\infty,s^{-2}\|D\|_2\}\le u
\]
with $u$ small compared to the width loss, these equations are
\[
 \nabla(aD+A+X)+R+Y=0,\quad
 \|X\|_2\le O_*(s^2(\epsilon u+u^2)),\quad
 \|Y\|_1\le O_*(s^3(\epsilon u+u^2)).
\]
Indeed the previous expansion applies at the nodes without the
factor $g'$. Use \eqref{eq:sample} also for the displaced
coefficients. In particular $X_j$ is the change in $A_j+a_jD_j$
from moving its base phase by $w_j$, and $Y$ contains the change
of $R$, the mismatch of the two backward arguments, and the
quadratic neighbor terms. All these bounds hold for complex
increments. The displacement margins hold since
$|D_j|\le 2\|w\|_\infty$.

Use \eqref{eq:dir} on the linear part, moving the errors to the
right. In the displayed scaled norm the image of zero is bounded
by $P\epsilon$ for a fixed polynomial $P$ in $K+\eta^{-1}$, using
$q s\le 2K$. The difference from that image is bounded by
$O_*(\epsilon u+u^2)$. On the ball of radius $2P\epsilon$ the
derivative of that difference is $O_*(\epsilon)$ by the
one-dimensional Cauchy estimate on complex lines using the
doubled ball. This proves contraction and holomorphic dependence
on $y$, with real symmetry.

\paragraph{Rephasing.}
On the real axis the resulting path starts in the band and
returns in base with displacement $2\pi l$. By the periodic
data above it lies on the unique periodic graph and closes also
in momentum. In the $V$ coordinate its nodes
$y_j=y+jt_0+w_j(y)$ are iterates of $y_1$. Consequently
\[
          G(y)=y+q^{-1}\sum_{j=0}^{q-1} w_j(y)
\]
satisfies $G(y_1)=G(y)+t_0$. It differs from the identity by
$O_*(s\epsilon)$, with derivative difference $O_*(\epsilon)$
on a smaller strip. Its inverse $g=\id+w$ exists there after
another restriction by contraction. The lift $V\circ g$ solves
the exact equation by the identity theorem, from the real circle.
For this $w$ the estimate on $\Delta_{t_0}w$ in \eqref{eq:ws}
requires the discrete norm, not the largest node error. Indeed
\[
        (\Delta_{t_0}w)(y+jt_0)=D_j(g(y))
\]
by the conjugacy, with the $D$ on the right from the chain with fixed endpoints.
Square, average over $j$ and integrate on a horizontal line.
The uniform discrete bound at the complex initial phase $g(y)$
gives exactly the required $L^2$ estimate.

\paragraph{First jet.}
First hold this $w$ independent of $t$ in a disk of radius
$\eta s^2/30$ about $t_0$. Then \eqref{eq:ws} persists since
$\|w'\|_\infty=O_*(\epsilon)$. By \eqref{eq:quad} the scaled
derivative $s^2\partial_t E_t(V\circ g)$ at $t_0$ has the form
$\nabla_{t_0} B+C$ with bounds $O_*(s^2\epsilon)$ in $L^2$
and $O_*(s^3\epsilon)$ in $L^1$, respectively. Differentiation
of the shift itself puts $s^2 T_{-t_0}(A+aD+X)'$ into $C$,
with the stated bound.

This derivative has zero cyclic mean. Indeed, at an exact lift $W$
and with any assigned derivative $\dot W$, direct differentiation,
as in \cite[``Setup'', (1)]{Joint}, gives
\[
       \partial_t E_t(W)=
       \nabla_t\{a_t(W)(1+\Delta_t(\dot W/W'))\}.
\]
In particular $C$ has zero cyclic mean. Solve
$\nabla_{t_0}(a_{t_0}(V\circ g)\Delta_{t_0} z)
=-\nabla_{t_0}B-C$ by the cyclic inverse in \eqref{eq:dir}.
The real part bounds persist for the new coefficient by
\eqref{eq:ws} and Cauchy. The zero-mean choice along each
cycle gives a single holomorphic function by uniqueness under
cyclic shifts. Sampling and \eqref{eq:dir} give
$\|z\|_\infty=O_*(s\epsilon)$ and
$\|\Delta_{t_0}z\|_2=O_*(s^2\epsilon)$, the latter again by
averaging over the cycle before integrating. Assign
$s^2\partial_t w=g' z$ at $t_0$. The induced change in the
scaled lift derivative is $(V\circ g)'z$, as required.
The product $g'z$ satisfies the same two bounds as $z$ since
$\|\Delta_{t_0}g'\|_2=O_*(s\epsilon)$.
Realize this jet by the affine function of $t$ on the small disk.
The shift change is again controlled by the spatial derivative.
Thus \eqref{eq:ws} holds there, and with
$G_1=A+a\Delta_t w$ the two jets at $t_0$ satisfy
\begin{equation}\label{eq:compatible}
       \nabla_t G_1+R=-\nabla_t X-Y
                  \quad\text{in value and first derivative}.
\end{equation}
Here $X$ and $Y$ and their scaled derivatives have the quadratic
bounds of \eqref{eq:quad}. These jets can be chosen separately
at each rational parameter.

\subsection{Two scaled Fourier divisions}

The use of the first jets to justify the second division follows
\cite[``One step'', ``Divisions'']{Joint}, \cite[\S4]{Phase} and
\cite[Lemmas 3.4--3.5]{Collar}.
We need estimates independent of $Q$ after accounting for exactly
one factor $Q$ per inverse. In particular we do not sum $O(Q)$
individual interpolation errors.

Let $S$ be a smooth even Fourier multiplier $\chi(n/N)$, equal to
one through $N$ and zero from $2N$ on, $0\le\chi\le1$.
It is uniformly bounded in the horizontal norms by periodization.
After a fixed fraction of the spatial loss, $1-S$ costs at most
$O_*(e^{-c_3 K\eta})$ in the same norms. Indeed decompose
$1-S$ into differences of successive doubled cutoffs. For positive
frequencies use an input row lower by $c_4\eta s$ and for negative
frequencies an input row higher by that amount. In a block at scale
$M$ the rescaled smooth multiplier is supported on $1\le|\xi|\le4$
and includes $e^{-c_4\eta s M|\xi|}$. Its inverse Fourier transform
has integral norm at most $C(1+\eta s M)^2 e^{-c_4\eta s M}$,
by bounding the symbol and two derivatives. Periodize and sum
over $M=2^jN$. We may arrange that the exponential above is
at most $\epsilon^2$ by the choice of $C_0$.

Let $\mathcal D$ be $\nabla_t$ or $\Delta_t$ with multiplier
$m_n=1-e^{-\ii nt}$ or $e^{\ii nt}-1$. For a mean-zero input $B$
write
\begin{equation}\label{eq:division}
 U_n(t)=\chi(n/N)\frac{B_n(t)-I_n}{m_n(t)},\qquad 0<|n|<2N.
\end{equation}
All other coefficients are zero. Subtract $I_n=B_n(t_n)$
if there is a zero $t_n$ in the designated intermediate disk,
and zero otherwise. There is at most one such zero per mode, as
$Ks$ is small. The first division uses intermediate radius
$(d-\eta/4)s^2$ and output radius $(d-\eta/3)s^2$.
The second uses $(d-2\eta/3)s^2$ and $(d-3\eta/4)s^2$ respectively.
Here and below disks are centered at $\alpha$.
The inputs will be available with a further margin of at least
$\eta s^2/20$ around the intermediate disk. All subtractions remove
the singularity in that mode and preserve real symmetry.

There are only $O_*(1)$ indices requiring subtraction. To see this,
split the retained range into blocks of at most $\lfloor Q/4\rfloor$
consecutive indices. In each block the points $n\Re t$ modulo
$2\pi$ are separated by $c_5/Q$ by the convergent comparison.
An index with a zero in the original disk has $n\alpha$ within
$O(K/Q)$ of $2\pi\ZZ$. This proves the count. Moreover, on an
output disk, for indices without subtraction
\begin{equation}\label{eq:grid}
                    \sum |m_n(t)|^{-2}\le O_*(Q^2).
\end{equation}
Indeed there is a lower bound $c_6\eta/Q$ even for the closest
point in each block. For $|n|\le Q/4$ use the direct comparison,
and otherwise use the distance to the excluded zeros and
$|\Im(nt)|\le 2K s$. For the other points sum reciprocal squares
by separation. For each subtracted mode the difference quotient
in \eqref{eq:division} costs $O_*(Q)$ on the supremum of that
coefficient by Cauchy and $|n|\ge Q/4$, using
$|m_n(t)|\ge c_7|n||t-t_n|$. These arguments apply on each
horizontal row, including its Fourier weights.

By Parseval and the coefficient bound by the $L^1$ norm,
\eqref{eq:grid} gives $\|U\|_2\le O_*(Q\|B\|_1)$.
By Cauchy--Schwarz on the Fourier sum it also gives
$\|U\|_\infty\le O_*(Q\|B\|_2)$. The subtracted modes obey the
same bounds by their count and the difference quotient estimate.

\paragraph{First division.}
Use $B=-R$ and $\mathcal D=\nabla_t$, calling the result $H$.
At every included zero, \eqref{eq:compatible} gives
$R_n(t_n)=-Y_n(t_n)$, bounded on each retained horizontal row
with its Fourier weight by $O_*(s^3\epsilon^2)$. Thus
\[
         \|H\|_2\le O_*(s^2\epsilon),\qquad
         \|\nabla_t H+R\|_1\le O_*(s^3\epsilon^2)
\]
by the tail estimate and the count. Set
\[
 B=\frac{H-A+C}{a},\qquad
 C=-\frac{\av{(H-A)/a}}{\av{1/a}} .
\]
Then $\av{B}=0$ and $\|B\|_2\le O_*(s^2\epsilon)$.

\paragraph{Testing the second division.}
Fix a rational $t_0$ at any included zero for the second
division, and take the local $w$ from the compatibility argument.
We claim at that parameter that
\begin{equation}\label{eq:testing}
      \|H-G_1+\av{G_1}\|_2\le O_*(s^2\epsilon^2).
\end{equation}
For each retained nonzero mode, using the first multiplier,
\[
 m_n(H_n-\chi(n/N)(G_1)_n)
        =\chi(n/N)(m_n X_n+Y_n-I_n)
\]
in value and first derivative, with $I_n$ from the first division
of $-R$. If $m_n(t_0)\ne0$, the reciprocal squares sum to
$O_*(Q^2)$ since the nonzero grid residues modulo $q$ repeat at most
$1+4N/q$ times and $Q/4\le q\le 2N$. Estimate $X$ directly in
$L^2$ and use the $L^1$ bound on $Y$ and the individual interpolation
bounds for the other terms. If $m_n(t_0)=0$, differentiate
the identity. The derivative of the constant $I_n$ vanishes, and
$|m_n'(t_0)|=|n|\ge Q/4$. Hence the contribution besides $X$ in
each such mode has size at most
$O_*(s^3\epsilon^2/(s^2 Q))=O_*(s^2\epsilon^2)$ with row weight.
There are $O_*(1)$ such modes. The tail of $G_1$ satisfies the
required bound by smooth truncation. This proves \eqref{eq:testing}.
Since $(G_1-A)/a=\Delta_{t_0}w$ has zero mean, the choice of $C$
now gives
\[
                  \|B-\Delta_{t_0}w\|_2\le O_*(s^2\epsilon^2).
\]
In particular every coefficient to be subtracted from $B$ in the
second division is of this size, with row weight.

\paragraph{Update.}
Apply \eqref{eq:division} with $\mathcal D=\Delta_t$ to $B$,
calling the resulting global correction $v$. We have
\[
    \|v\|_\infty\le O_*(s\epsilon),\qquad
    \|\Delta_t v-B\|_2\le O_*(s^2\epsilon^2).
\]
Use \eqref{eq:quad} with $w=v$. The new pair for $V\circ(\id+v)$
can be taken to be
\[
        A_{\rm new}=a(\Delta_t v-B)+X,\qquad
        R_{\rm new}=\nabla_t H+R+Y .
\]
Their norms satisfy \eqref{eq:pair} with $\epsilon$ replaced by
$O_*(\epsilon^2)$. The new remainder $R_{\rm new}$ has zero mean by the
Euler mean identity. The lift changes by $O_*(s\epsilon)$ and
its derivative by $O_*(\epsilon)$.

We now fix the order of the restrictions. All rational compatibility estimates use the
original coefficients on their small parameter disks and the
first third of the spatial loss. Up to another third of
the spatial loss is used through \eqref{eq:testing}, including the tails,
and the final third for the second division and the update. Within
each part there are only finitely many successive restrictions,
independent of all parameters and of the number of tested
rationals. The first output disk contains the second intermediate
disk with more than the required margin. This accounts for all
uses of Cauchy, shifts and composition.

\subsection{Iteration}
Start with a fixed small $\epsilon_0$ in \eqref{eq:startpair},
possible for sufficiently large $Q$. Choose
\[
 \epsilon_j=\epsilon_0^{(3/2)^j},\qquad \eta_j=\eta_0 2^{-j},
 \qquad K_j=\left\lceil C_0\eta_j^{-1}\log(1/\epsilon_j)\right\rceil ,
\]
where $2\eta_0$ is a small fraction of the two original scaled
widths. Then $K_j+\eta_j^{-1}\le C(1+\log(1/\epsilon_0))3^j$.
With $\epsilon_0$ sufficiently small all polynomial losses are
absorbed by $\epsilon_j^{-1/2}$, and the sum of the first derivative
changes can be made arbitrarily small. This keeps all fixed margins.
Stop at the first $\epsilon_j\le s^{m+2}$. Up to this time
$K_j+\eta_j^{-1}$ is bounded by a fixed power of $\log Q$ for
large $Q$, so the smallness assumption involving $s$ also holds.
Finally convert the $L^2,L^1$ estimates to suprema on a slightly
smaller strip by the local bounds, at costs $O(s^{-1/2})$ and
$O(s^{-1})$ respectively. This proves Proposition~\ref{prop:scaled}.
\section{Completion of the chart}\label{sec:finish}

We use Chen's interior iteration \cite[``One step'' and ``Convergence and interpretation'']{Joint},
based on the rational compatibility and buffered divisions of
\cite[Proposition 3.3 and Lemmas 3.4--3.5]{Collar} and
\cite[Proposition 4.3 and Lemmas 4.4--4.5]{Phase}.
We detail the estimates because both initial widths now tend to zero
and derivatives of the initial lift beyond the first spatial derivative
need not have fixed bounds. At the end we recover the Jacobian from
the equation itself.

\subsection*{A uniform step}
Use widths $0<d<S/4<1/4$ about $\alpha$, a loss $0<\delta<d/100$,
and the domains
\[
 D_j^\nu=\{ |t-\alpha|<d-j\delta,\quad
       |\Im y|<S-j\delta-\nu|\Im t|\},\qquad
 Y_j=\{|\Im y|<S-j\delta\}.
\]
Take $\nu=0,1/2,1$. Write
\[
 \partial=T_{t/2}-T_{-t/2},\qquad b=T_{-t/2}a_t(V).
\]
Thus $\partial(b\partial w)=\nabla_t(a_t(V)\Delta_t w)$.
The trial lifts are real-symmetric on $D_0^0$ with $V-y$ bounded.
We use fixed upper bounds on the moduli and positive lower bounds on
the real parts of $V',1/V'$ there and of $b,1/b$ on $D_0^{1/2}$.
We keep a fixed margin for the action arguments in their analytic
domain and for the real states in the filled band.

Suppose $\sup_{D_0^1}|E|\le\epsilon<1$. Take $N\ge1$ with
$e^{-N\delta}\le\epsilon$, put $P=1+N+\delta^{-1}$ and write
$O_P(r)$ for a bound $CP^B r$, with fixed constants allowed to
increase finitely often. Under a smallness condition $CP^B\epsilon<1$
we will obtain a correction $U$ satisfying
\begin{equation}\label{eq:finish-step}
 \sup_{D_{20}^0}(|U|+|U'|)=O_P(\epsilon),\qquad
 \sup_{D_{20}^1}|E_t(V+U)|=O_P(\epsilon^2).
\end{equation}
The constants depend only on the indicated fixed bounds and margins.
A polydisk of radius $\delta/4$ at any point of $D_{j+1}^\nu$
lies in $D_j^\nu$. Thus a fixed number of derivatives in either
variable costs only powers of $P$ after one such loss. For the lift
we apply this to its periodic displacement.

\paragraph{Data at rational steps.}
Differentiating the Euler expression gives
\[
 D_V E[V'w]=(Ew)'+\partial(b\partial w),\qquad
 \dot E_*=\partial\{b_*(1+\partial z)\},\quad
 z=\dot V_*/V_*'.
\]
The second formula is at a solution for one step, with an arbitrary
assigned first parameter derivative. The explicit shift derivatives
contribute $a_t-T_{-t}a_t=\partial b$.
These are the unscaled identities of \cite[(1)]{Joint}.

Fix a reduced $t_0=2\pi l/q$ with $q\le N$ and
$|t_0-\alpha|<d-2\delta$. At this step put
$V_j=V(y+jt_0,t_0)$ and use nodes $V_j+V_j'\xi_j$,
$\xi_0=\xi_q=0$. Weight each interior stationary equation by
$V_j'$. At zero its derivative in the node corrections is
\[
 a_j(\xi_{j+1}-\xi_j)-a_{j-1}(\xi_j-\xi_{j-1})
       +\big(E'-V''E/V'\big)_j\xi_j ,
 \qquad a_j=a_{t_0}(V)(y+jt_0).
\]
The first two terms have inverse norm $O(q^2)$ in the maximum norm.
Indeed summing once determines the fluxes up to a constant, which
is fixed by the vanishing sum of the increments since
$|\sum_j 1/a_j|\ge c q$. The potential is $O(\epsilon/\delta)$ on
$Y_1$. The nonlinear remainder is uniformly quadratic since each
equation involves only three nodes and bounded first derivatives as
weights. A Neumann series and contraction give holomorphic
corrections of size $O(q^2\epsilon)$ there, real on the real axis.

For real $y$ the resulting chain starts in the band and has base
increment $2\pi l$ at the return. By the periodic graph property
it closes in momentum as well. Inverting $V(\cdot,t_0)$ at the nodes
gives phases $y_j=y+jt_0+O_P(\epsilon)$ on $Y_2$.
Indeed $V'$ has real part bounded below, so on disks of radius
$\delta/2$ about the old phases the boundary images stay at
distance at least $c\delta$ from the center images.
On the real axis the phases are iterates of the same lift $y_1$,
with $y_q=y+2\pi l$. Hence
\[
 G(y)=q^{-1}\sum_{j=0}^{q-1}(y_j-jt_0),\qquad
 G(y_1)=G(y)+t_0 .
\]
On $Y_3$, $G-\id$ and its derivative are $O_P(\epsilon)$.
Inverting on $Y_4$ gives an exact lift
$V_*=V(G^{-1},t_0)$ there by the real identity and continuation.

Initially assign $\dot V_*=V_t(\cdot,t_0)$.
The resulting $\dot E_*$ is $O_P(\epsilon)$ on $Y_6$ by Cauchy
applied to $E$ and the change of lift $V_*-V=O_P(\epsilon)$.
Indeed all terms involving the assigned derivative or its spatial
derivatives cost at most fixed powers of $P$. For the cyclic mean
$\Pi=q^{-1}\sum_{j=0}^{q-1}T_{jt_0}$ the differentiated identity gives
$\Pi\dot E_*=0$.
On $\ker\Pi$ the operator $\partial$ has inverse
$q^{-1}\sum_{j=0}^{q-1}j T_{(j+1/2)t_0}$ by telescoping.
With $h=-\partial^{-1}\dot E_*$ solve
\[
 \partial z_1=b_*^{-1}
     \left(h-\frac{\Pi(b_*^{-1}h)}{\Pi(b_*^{-1})}\right).
\]
The right side has zero cyclic mean and the denominator stays
bounded away from zero by the small change of lift.
Adding $V_*'z_1$ to the assigned derivative kills the residual jet,
at cost $O_P(\epsilon)$.

At $t_0$ define the value and first derivative of $w$ by requiring
$V+V'w$ to have the corrected jet. Both are $O_P(\epsilon)$.
Taylor expansion in the lift now gives, with $g=b\partial w$,
\begin{equation}\label{eq:finish-compat}
 E+\partial g=O_P(\epsilon^2),\qquad
 \frac{\dd}{\dd t}(E+\partial g)=O_P(\epsilon^2)
 \quad\text{on }Y_{10}.
\end{equation}
In fact $(Ew)'$ and its parameter derivative contain two small
factors, as does the differentiated quadratic remainder, including
terms differentiated through the shifts. These jets are assigned
separately at each rational parameter.

\paragraph{Two divisions.}
We record the estimates from \cite[(3)--(4)]{Joint} in these widths.
For a mean-zero function $W$ bounded by $M$ on $D_j^\nu$ with
$\nu=1$ or $1/2$, retain the modes $0<|n|\le N$.
For each such mode take the zeros $t_i=2\pi i/n$, $i\in\ZZ$,
of $d_n(t)=2\ii\sin(nt/2)$ satisfying
$|t_i-\alpha|<d-k\delta$. Suppose
$|W_n(t_i)|\le\eta e^{-|n|(S-l_0\delta)}$ with
$k\ge j+1$ and $l_0\ge j$. Set
\[
 R_n(t)=\sum_i W_n(t_i)
  \frac{\sin(n(t-t_i)/2)}{n(t-t_i)/2},\qquad
 H_n=(W_n-R_n)/d_n ,
\]
and set the other coefficients of $H$ to zero. For any fixed integer
$J>\max(l_0,k+1)$,
\[
 \sup_{D_J^{\nu-1/2}} |H|=O_P(M+\eta),\qquad
 \sup_{D_J^\nu}|\partial H-W|=O_P(\eta+M e^{-N\delta}).
\]
Indeed the interpolant removes all poles in the smaller disk.
Its kernels cost at most $e^{|n\Im t|/2}$, with real derivatives
bounded by $|n|$ on the real axis. Outside disks of radius
$\min(\delta,1/N)/4$ about the zeros the inverse divisor costs
$CP e^{-|n\Im t|/2}$. On disks meeting the smaller domain the
maximum principle gives the same coefficient estimates since the
exponents change by bounded amounts. Combining these bounds with
$|W_n|\le M e^{-|n|(S-j\delta-\nu|\Im t|)}$ and summing proves the
first estimate. The second follows by summing the interpolants and
the omitted tail. The number of centers per mode is $O(1+N)$.

First use $W=-E$, $(j,\nu,l_0,k,J)=(0,1,10,3,11)$.
At a retained zero, \eqref{eq:finish-compat} gives the required
estimate with $\eta=O_P(\epsilon^2)$. For this output $H$ form
\[
 B=b^{-1}(H+\lambda),\qquad
 \lambda=-\av{b^{-1}H}/\av{b^{-1}} .
\]
We have $B=O_P(\epsilon)$ on $D_{12}^{1/2}$ with zero mean.
At each reduced $t_0$ as above with $|t_0-\alpha|<d-14\delta$,
compare $H$ with the jet $g$ via
\[
 d_n(H_n-g_n)=-(E+\partial g)_n-R_n .
\]
For retained modes the right side and its first jet are
$O_P(\epsilon^2 e^{-|n|(S-10\delta)})$ by
\eqref{eq:finish-compat} and the real derivative estimate on the
interpolant. If $d_n(t_0)\ne0$, its modulus is at least $c/q$.
At a zero differentiate instead, using $|d_n'(t_0)|=|n|$.
This controls the value of $H_n-g_n$ in either case.
The omitted tail of $g$ costs $O_P(\epsilon e^{-3N\delta})$
on $Y_{13}$. There we get
\[
 H=g-\av{g}+O_P(\epsilon^2),\qquad
 B=\partial w+O_P(\epsilon^2),
\]
since $\av{b^{-1}g}=0$. At a zero of $d_n$ the corresponding
coefficient of $\partial w$ is zero. Thus the second division,
with $W=B$ and $(j,\nu,l_0,k,J)=(12,1/2,13,15,17)$, again has
$\eta=O_P(\epsilon^2)$. Its output $v$ is $O_P(\epsilon)$ on
$D_{17}^0$ and $\partial v-B=O_P(\epsilon^2)$ on $D_{17}^{1/2}$.
Consequently $E+\partial(b\partial v)=O_P(\epsilon^2)$ on
$D_{18}^1$. Taking $U=V'v$ gives \eqref{eq:finish-step} by the
linearization, Cauchy and the quadratic Taylor remainder.
All divisions and mean adjustments preserve real symmetry.

\subsection*{Convergence and identification}
Start with $S=c_1s$, $d=c_2s^2$ inside the preceding domains,
using smaller fixed constants to allow for all shifts. Use
$\epsilon_i=d^{m_0(3/2)^i}$, $\delta_i=d\,2^{-i}/256$ and
$N_i=\lceil\delta_i^{-1}\log(1/\epsilon_i)\rceil$ at step $i\ge0$,
subtracting $20\delta_i$ from both current widths after that step.
Fix $m_0$ large compared with the exponent in \eqref{eq:finish-step}
and the smallness condition. The preceding construction with any
fixed $m>2m_0$ gives the initial error bound for $s$ small enough.
The polynomial exponents use only the fixed number of operations
in the step, independently of $m$. Since
$P_i\le C_{m_0}d^{-2}3^i$, we have
$CP_i^B\epsilon_i^{1/2}<1$ uniformly for small $d$.
This gives the next error bound. The corrections and their first
spatial derivatives sum to $o(d^2)$, preserving the fixed margins
with room to spare. The surviving widths exceed $S/2,d/2$.
Cauchy gives $o(d)$ for the change in first parameter derivative
on the half-widths. Thus the limiting analytic lift $V$ solves
$E_t(V)=0$.

For real arguments put
\[
 \Phi(y,t)=\big(V(y,t),L_1(V,T_t V)\big),\qquad z=V_t/V'.
\]
The Euler equation gives $F\circ\Phi(y,t)=\Phi(y+t,t)$.
Direct differentiation gives
$\det D\Phi=a_t(V)(1+\Delta_t z)$. By area preservation this
determinant is invariant under $y\mapsto y+t$, hence independent
of $y$ at irrational steps and then at every step by continuity.
Dividing by $a_t(V)$ and averaging yields
\[
 \det D\Phi=\frac{1}{\av{1/a_t(V)}}>0 .
\]
Since $V$ is increasing of degree one, the momentum at fixed base
has strictly positive derivative $\det D\Phi/V'$ in $t$.
This gives an analytic chart. Its rational circles are exactly the
periodic graphs by uniqueness in the band. Continuity identifies
all the remaining circles, including the given irrational one.
This proves Theorem~\ref{thm:main}.
\section{A single invariant graph}\label{sec:single}

We prove Theorem~\ref{thm:single}. Here the step is fixed at
$\alpha$. We can dispense with all neighboring graphs when the
two divisions have suitable bounds along a sequence of scales.

\paragraph{Choice of scales.}
For an integer $Q\ge1$ and fixed $c>0$, $\tau\ge2$, require
\begin{equation}\label{eq:single-scale}
 \operatorname{dist}(n\alpha,2\pi\ZZ)
        \ge \frac{c}{Q(1+n/Q)^\tau}\qquad(n\ge1).
\end{equation}
This condition excludes the rational steps, for which the left side
vanishes at some $n\ge1$.
Already for $\tau=2$ and each $Q$, the normalized measure of the set of $\alpha$ in
$\TT$ failing this test is at most
\[
        \sum_{n\ge1}\frac{c}{\pi Q(1+n/Q)^2}\le c/\pi ,
\]
since multiplication by $n$ preserves normalized measure.
The set failing for every sufficiently large $Q$ has measure at
most $c/\pi$ as well. Taking $c\downarrow0$ along a sequence
proves that almost every step admits a fixed $c>0$ and arbitrarily
large $Q$ satisfying \eqref{eq:single-scale} with $\tau=2$.

\paragraph{Dimension of the exceptional set.}
Allowing $\tau$ to depend on the step gives a stronger conclusion.
Write $\theta$ for the fractional part of $\alpha/(2\pi)$, assumed
irrational, and $p_j/q_j$ for its regular continued fraction
convergents. We claim that
\[
     \limsup_{j\to\infty}j^{-1}\log q_j<\infty
     \quad\Longrightarrow\quad
     \text{\eqref{eq:single-scale} holds for arbitrarily large $Q$
     with fixed $c,\tau$.}
\]
Recall that for digits $a_j\ge1$ the columns $(p_j,q_j)$ satisfy
the recurrence
\[
 (p_j,q_j)=a_j(p_{j-1},q_{j-1})+(p_{j-2},q_{j-2})
\]
from $(p_{-1},q_{-1})=(1,0)$, $(p_0,q_0)=(0,1)$.
Consecutive columns have determinant $\pm1$. Substituting the
remaining tail $0<u<1$ gives
$\theta=(p_j+u p_{j-1})/(q_j+u q_{j-1})$.
Thus all numbers sharing the first $j$ digits lie in an interval of
length at most $q_j^{-2}$, with one endpoint $p_j/q_j$.

Choose $H$ greater than the displayed limsup. The sequence
$\log q_j-Hj$ tends to $-\infty$, so it attains its maximum on
every tail. In particular there are arbitrarily large $k$ for which
$q_m\le q_k\exp(H(m-k))$ for all $m\ge k$. Set $Q=q_k$.
Given $n\ge1$ choose the first $m\ge k$ with $q_m\ge2n$.
Comparison with the reduced fraction $p_m/q_m$ gives
\[
 \operatorname{dist}(n\theta,\ZZ)
               \ge q_m^{-1}-nq_m^{-2}\ge (2q_m)^{-1}.
\]
If $m>k$, then $2n>q_{m-1}\ge Q\,2^{\lfloor(m-1-k)/2\rfloor}$
since $q_{j+2}\ge2q_j$. Hence $q_m\le C_H Q(1+n/Q)^\tau$
for $\tau=\max(2,2H/\log 2)$, also valid for $m=k$.
This proves the claim.

For any $\sigma>1/2$ choose $0<\xi<2\sigma-1$.
The sum of the $\sigma$ powers of the lengths of the order $j$
intervals with $q_j>e^{Aj}$ is at most
\[
 e^{-(2\sigma-1-\xi)Aj}
 \sum_{a_1,\ldots,a_j\ge1} q_j^{-1-\xi}
 \le e^{-(2\sigma-1-\xi)Aj}
        \left(\sum_{a\ge1} a^{-1-\xi}\right)^j ,
\]
using $q_j\ge a_1\cdots a_j$. Fix $A$ large enough that this is
summable in $j$. The set where the limsup is infinite is covered
by these intervals with arbitrarily large starting order, so its
$\sigma$-dimensional Hausdorff measure is zero. This proves the
dimension bound $1/2$, since rational steps form a countable set.

\paragraph{Two exact divisions.}
Fix a step satisfying \eqref{eq:single-scale} along an unbounded
sequence and put $s=1/Q$ on that sequence. For $K\ge1$
the points $n\alpha$ with $|n|\le KQ$, including $0$, are pairwise
separated modulo $2\pi$ by at least $c/(Q(1+2K)^\tau)$.
Ordering distances from zero on each side gives
\[
   \sum_{0<|n|\le KQ}|e^{\ii n\alpha}-1|^{-2}
                       \le C_{c,\tau} Q^2(1+K)^{2\tau} .
\]
For $0<\eta<1$, summing over the first block $|n|\le Q$ and
dyadic blocks beyond it yields
\[
   \sum_{n\ne0}\frac{e^{-2\eta s|n|}}{|e^{\ii n\alpha}-1|^2}
                       \le C_{c,\tau} Q^2\eta^{-2\tau}.
\]
Consequently each zero-mean inverse of $\nabla_\alpha$ or
$\Delta_\alpha$ costs at most $C_{c,\tau} Q\eta^{-\tau}$ from $L^1$ to
$L^2$ and from $L^2$ to supremum norm, on losing $\eta s$ of strip
width. Indeed for each output row use the input row $\eta s$
lower for positive modes and $\eta s$ higher for negative modes.
The first estimate follows by bounding each input coefficient by
the row $L^1$ norm and applying Parseval to the output. For the
second use Parseval on the input and Cauchy--Schwarz in the
output series.

\paragraph{Iteration at fixed step.}
Start with Lemma~\ref{lem:smooth}. At each stage write
\[
 E_\alpha(V)=\nabla_\alpha A+R,\qquad
 \|A\|_2\le s^2\lambda,\qquad \|R\|_1\le s^3\lambda .
\]
The mean of $R$ is zero. Write $a=a_\alpha(V)$. With $\eta s$
the total width loss at this stage, use fixed fractions of this
loss to solve
\[
 \nabla_\alpha H=-R,\quad
 D=a^{-1}(H-A+C),\quad \av{D}=0,\quad
 \Delta_\alpha w=D .
\]
Take $H,w$ of mean zero. The constant $C$ exists since
$\Re\av{a^{-1}}$ is bounded below. The two estimates give
\[
 \|H\|_2+\|D\|_2\le C_{c,\tau}'\eta^{-\tau}s^2\lambda,\qquad
 \|w\|_\infty\le C_{c,\tau}'\eta^{-2\tau}s\lambda .
\]
In particular $\nabla_\alpha(A+aD)+R=0$ exactly.

Apply the change $V\mapsto V\circ(\id+w)$ and the quadratic
estimate \eqref{eq:quad} of Section~\ref{sec:scaled} at fixed
step. This estimate only uses the analytic action and strip
bounds. Here the shifts are real and preserve every strip.
The displacement bounds $\|w\|_\infty$ and
$\|D\|_\infty\le 2\|w\|_\infty$ suffice to fit all compositions
within the width loss. Thus the proof of \eqref{eq:quad} uses
only powers of $\eta^{-1}$ in the scaled bounds, with no
smallness requirement on $s$ relative to $\eta$. There is no
parameter derivative or rational compatibility to check.
With constants $C_*,B$ independent of $Q$,
increasing them if necessary, the new error parameter is at most
$C_*\eta^{-B}\lambda^2$ provided $C_*\eta^{-B}\lambda$ is small.
The changes in the lift divided by $s$ and in its first derivative
are at most $C_*\eta^{-B}\lambda$ by Cauchy's estimate.

Take $\eta_j=2^{-j-2}$, $j\ge0$. For a sufficiently small fixed
$\lambda_0>0$ the bounds close with
$\lambda_j=\lambda_0^{(3/2)^j}$ since
$C_*\eta_j^{-B}\lambda_j^{1/2}$ is uniformly small.
The summed changes can be made arbitrarily small, preserving
the bounds on the derivatives, mixed coefficient and reciprocals,
and the fixed analytic neighborhood of the action arguments.
Lemma~\ref{lem:smooth} supplies this initial smallness by choosing
one sufficiently large admissible $Q$. The limit has width at
least $s/2$ and solves the Euler equation by convergence on smaller
strips. In particular convergence of the residual in the stated
integral norms suffices by the holomorphic mean value bound.

The limiting lift $\widehat V$ has positive derivative.
Together with $L_1(\widehat V,T_\alpha\widehat V)$ it therefore
parametrizes an analytic invariant graph with the given rotation.
The graph lies arbitrarily close to the original one for large
$Q$. If the two were disjoint, positive twist would strictly order
their base successors. In the original rotation coordinate the new
successor would then differ from translation by $\alpha$ by a
uniform amount of one sign, which changes the rotation number.
Thus they intersect, and minimality gives equality. Finally
$V_0^{-1}\circ\widehat V$ commutes with an irrational rotation and
is a translation. Hence $V_0$ itself is analytic.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}